\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Locally soluble quartics in three and four variables},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Locally soluble quartics in three and four variables}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a totally real multiquadratic extension of the rationals
in which solubility of smooth geometrically integral quartics in
three or four variables is undecidable, even for equations with real
points and smooth integral points at every prime.
The same reduction works in every ring between the full ring of
integers and the field.
An explicit descent keeps an elliptic curve down to two affine
points, so a global solution must represent one of two prescribed
values of a quadratic form.
We exclude these values at separate primes and use Maynard's
theorem on clusters of primes to produce integral witnesses
when the input is accepted.
In four variables, a theorem of Frei and Tinkov\'a supplies
three primes satisfying a linear equation. This gives a single
quartic family with a many-one complete parameter set over
both the field and its integers.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.

\tableofcontents
\section{Introduction}

For an equation in three variables, can an algorithm decide
solubility once all the usual local tests have passed?
We answer this question over a particular infinite algebraic
extension and its full ring of integers. The field itself
has decidable membership and a decidable root
problem for univariate polynomials. A single field works in both arities.

\begin{definition}
Fix an effective algebraic closure of \(\Q\).
A field \(L\) inside it has effective Northcott if one
can list all its elements of absolute multiplicative Weil
height at most any given rational bound \(B\ge1\).
We call an equation locally soluble here if it has a real
point and a point in \(\Z_p\) with a unit partial derivative
for every prime \(p\). A many-one complete set is a
computably enumerable set to which every computably
enumerable set reduces by a total computable map preserving
membership in both directions.
\end{definition}

Write
\[
 B_a=Y^2+XY+(1-a)X^2/4,\qquad
 H=B_a+cW^2-t,\qquad F_{a,t,c}=H(H+1)-Z^3 ,
\]
where \(a>0\) is one modulo four. We omit \(W\) for \(c=0\).

\begin{restated}{th:elliptic104}
There is a decidable totally real multiquadratic field \(L\)
of infinite degree with effective Northcott for which solubility
of the smooth geometrically integral locally soluble quartics
\(F_{a,t,c}=0\) is undecidable over each
\(\mathcal O_L\subseteq R\subseteq L\), both for \(c=0\)
and for \(c\ne0\), even excluding products with an affine
line over \(\mathbb C\). In each arity a complete set reduces
to a fixed-length disjunction of these tests.
Positive instances have a witness in the ring of integers
of a subfield of degree at most four, and every test at
a negative instance fails over \(L\).
For \(t=5e+2,\ e\in\mathbb N\), the set of parameters with
a point on \(F_{5,t,0}=0\) is many-one complete over \(L\).
The single family \(F_{5,t,5t(t-1)}=0\) admits one many-one
reduction for all the rings, with integral witnesses of degree
at most eight on positive inputs of the reduction.
\end{restated}

The degree in the unknowns is four throughout. Counting the
parameter too gives degree four in the ternary family and
eight in the quaternary family. For arbitrary intermediate rings we have no need
of a membership algorithm for the ring.

\begin{restated}{th:combine104}
Over all these rings simultaneously, the existence of
a point on one smooth geometrically integral locally
soluble hypersurface in three or four unknowns can
encode halting on input zero. The degree is bounded by
an absolute constant. Positive inputs have integral
witnesses defined over a subfield of degree at most four.
\end{restated}

The degree of this last equation may exceed four.
The distinction matters because the prime theorem tells
us that a pair of shifts works without telling us which
pair it will be. For the four-variable family with a degree-eight
witness bound we can prescribe a linear relation on three primes
instead, by Frei and Tinkov\'a~\cite[Corollary~1.6]{FT50}.

\paragraph{Precedents.}
Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} proved the representation theorem
underlying the negative solution to Hilbert's tenth
problem over the integers with unrestricted arity.
The preprint of Sun and Xie~\cite{SX} gives bounds
of four nonnegative or five unrestricted integer variables.
Here we allow algebraic integers in an infinite extension
and impose local and geometric restrictions on the equations.
Poonen~\cite{Poonen03} used an elliptic curve and a
choice of inverted primes to obtain undecidability in
a large subring of \(\Q\). Mazur and Rubin~\cite{MR104}
studied changes of Selmer rank under quadratic twists
and applications to Hilbert's tenth problem.
The local mechanism in their Lemma~2.10 explains the
choice of primes at which the two-torsion cubic has no
root. We give the descent needed here directly.
The finite-height property of multiquadratic fields falls
under Bombieri and Zannier~\cite{BZ103}. We need an
effective cutoff on the layers, which we prove below.

Ganz~\cite[Theorem~5.2(3) and Proposition~5.13(2)]{Ganz103}
separates root tests and Diophantine problems over algebraic
fields, and gives a binary norm construction using a
transcendental element. Our earlier norm construction
over a totally real algebraic field used the bound on
all conjugates of an algebraic integer to impose an
equality. That argument fails for elements with denominators.
Here elliptic descent supplies an equality over the entire
field, and Maynard's theorem~\cite[Theorem~3.5]{May73}
lets us realise the positive cases by algebraic integers
without inverting primes. None of the arguments requires
an \(abc\) inequality.

\paragraph{An example of the obstruction.}
For \(a=97873,\ t=1139241720\), take \(c=0\) or \(110\).
Projection sends a point to \((Z,H)\) on
\(y^2+y=x^3\). Over the rationals the only possibilities
are \((0,0)\) and \((0,-1)\). In the first case the
quadratic form must represent \(t\), and in the second
it must represent \(t-1\). But \(t\) is divisible by
five exactly once, and \(t-1\) by eleven exactly once.
The coefficients make both representations impossible
at the respective primes, as calculated in
Example~\ref{ex:quartic104}. The other branch still
gives local points, as Figure~\ref{fig:levels104} shows.

\begin{figure}[htbp]
\centering
\begin{tikzcd}[row sep=2em,column sep=5em]
 H=0 \arrow[d,swap,"{5}"] & H=-1 \arrow[d,"{11}"]\\
 B_a+cW^2=t \arrow[d,swap,"{11}"] &
 B_a+cW^2=t-1 \arrow[d,"{5}"]\\
 \text{soluble at }11 & \text{soluble at }5
\end{tikzcd}
\caption{The upper arrows name the primes excluding the
two global choices in the example. The lower arrows give
a soluble choice at each of those primes.}
\label{fig:levels104}
\end{figure}

The same equations acquire integral points after adjoining
\(\sqrt{194737}\) and \(\sqrt{7081}\).
These are quadratic integers in different subfields.
The construction varies the subfields in one infinite
extension. It leaves open the three- and four-variable
problems over the ordinary integers.

\section{A height bound for new elements}

The time at which an index enters a computably enumerable
set need not be bounded by a computable function of that
index. If a late entry forced the field to contain a
particular small square root, the proposed membership
algorithm could fail. The following bound, used also
in the earlier norm construction, allows us to decide
membership without knowing these entry times.

Write
\(K_{-1}=\Q\). At each stage \(n\ge0\) adjoin to \(K_{n-1}\)
the square roots of a finite list of positive integers
\(d_{n,1},\ldots,d_{n,k_n}\), obtaining \(K_n\). Empty lists
are allowed. Put \(L=\bigcup_n K_n\).

\begin{lemma}\label{lem:inertia103c}
Suppose the lists are computable by stage. At each nonempty stage
\(n\) suppose there is a finite set \(P_n\) of odd primes
\(p>2^n\) unramified in \(K_{n-1}\), such that
\[
 \big(v_p(d_{n,j})\bmod2\big)_{p\in P_n,\ 1\le j\le k_n}
              \quad\text{has rank }k_n\text{ over }\mathbb F_2 .
\]
Then \(L\) is a decidable subfield with effective Northcott,
and \(\mathcal O_L\) is decidable. For any
\(\alpha\in K_n\setminus K_{n-1}\) there is a \(p\in P_n\)
such that
\begin{equation}\label{eq:inertia103c}
                     p\le4\exp(4h(\alpha)),
\end{equation}
where \(h\) is the absolute logarithmic Weil height.
\end{lemma}

\begin{proof}
At an odd rational prime, adjoining square roots of units gives
at most an unramified extension of degree two. After that extension
it suffices to adjoin a square root of the uniformiser to obtain
all the remaining square roots. Thus at any prime in \(P_n\)
with a nonzero row, inertia in \(K_n/\Q\) has order two.
Its nonidentity element changes exactly the signs in that row.
It fixes \(K_{n-1}\). Since the rows span the whole sign space,
these elements generate \(\operatorname{Gal}(K_n/K_{n-1})\),
which has order \(2^{k_n}\). In particular some such element
\(\sigma\) moves \(\alpha\). The group over \(\Q\) is abelian,
so the same element belongs to inertia at every place over the
chosen \(p\).

Normalise the absolute values at \(v\mid p\) by \(|p|_v=p^{-1}\)
and use the usual local degree weights divided by \([K_n:\Q]\).
Since the ramification index is two,
\[
 |\alpha-\sigma\alpha|_v
 \le p^{-1/2}\max(1,|\alpha|_v)\max(1,|\sigma\alpha|_v).
\]
For a local integer this follows by reduction modulo the maximal
ideal. Otherwise apply that reduction to \(1/\alpha\) and use
\(|\sigma\alpha|_v=|\alpha|_v\).
At other finite places omit the factor \(p^{-1/2}\), and at
infinite places use 2 in its place. The product formula for the
nonzero difference gives
\[
              0\le\log2+2h(\alpha)-\tfrac12\log p .
\]
This proves \eqref{eq:inertia103c} even for nonintegral elements.

Given \(B\ge1\), choose \(n_0\) with \(2^{n_0}>4B^4\).
Every element of \(L\) of multiplicative height at most \(B\)
belongs to \(K_{n_0}\). This finite layer is computable.
For degrees \(d\le[K_{n_0}:\Q]\), the primitive integral
minimal polynomial of such an element has all coefficients
bounded by \(2^dB^d\), by expanding the product over its roots
and using the formula for the multiplicative height. Enumerate
these polynomials and test field membership and height at their
roots. The comparisons are effective since the multiplicative
height of an algebraic number is real algebraic. This gives
effective Northcott. For an arbitrary algebraic number take
a rational upper bound on its height in this algorithm.
Integrality is decided by its minimal polynomial.
\end{proof}

\section[Quartics over a field and its integers]{Quartics with the same decision problem over a field and its integers}
\label{sec:elliptic104}

An inequality at the real places can force an algebraic
integer to vanish. It gives much less information about a
field element with a denominator. We will instead use the
fact that an elliptic curve has only two affine points in
a suitable infinite field. An equation over the field will
then have just two possible values for a quadratic form.
We can exclude both values at negative inputs while retaining
smooth integral points at every prime.

For \(a>0\), \(a\equiv1\bmod4\), write
\begin{equation}\label{eq:chart104}
 \begin{aligned}
 B_a(X,Y)&=Y^2+XY+\frac{1-a}{4}X^2,\\
 H&=B_a(X,Y)+cW^2-t,\qquad
                 F_{a,t,c}=H(H+1)-Z^3 .
 \end{aligned}
\end{equation}
When \(c=0\) omit \(W\). In all applications \(t\ne0,1\).
A smooth integral point at \(p\) means a point in
\(\Z_p\) with at least one partial derivative a unit.

\begin{theorem}\label{th:elliptic104}
There exists a fixed infinite totally real multiquadratic
field \(L\) with decidable membership and effective Northcott
such that for every ring \(\mathcal O_L\subseteq R\subseteq L\)
the following hold.
\begin{enumerate}
\item In three and in four unknowns the existence of an
\(R\)-point on a single integer-coefficient quartic is
undecidable even on smooth geometrically integral affine
hypersurfaces with real points and smooth integral points
at every prime. It suffices to use \eqref{eq:chart104}.
None of the hypersurfaces used is a product with the
affine line over \(\mathbb C\).
\item More precisely, a many-one complete computably enumerable
set reduces in each arity to the disjunction of a fixed
number of such quartic tests. For a negative input none
has an \(L\)-point. For a positive input at least one
has an integral point defined over a subfield of degree
at most four over \(\Q\).
\item Put \(t=5e+2\) for \(e\in\mathbb N\). Over \(L\)
the parameters with a point on \(F_{5,t,0}=0\) form a
many-one complete set. In four variables the family
\begin{equation}\label{eq:one104}
                      F_{5,t,5t(t-1)}=0
\end{equation}
admits one many-one reduction for \emph{all} these
rings. Positive inputs of the reduction have an integral
witness in degree at most eight. The parameter set for
\eqref{eq:one104} is many-one complete over \(L\)
and over \(\mathcal O_L\). Every parameter in both
families satisfies the same geometric and local requirements.
\end{enumerate}
\end{theorem}

The proof occupies the rest of the section. We will also
give a single test in place of the disjunction in part (ii)
if the degree may increase by an absolute amount.

\subsection{A fixed elliptic curve}

Let \(\mathcal P\) be the primes \(p\equiv1\bmod24\) at
which two is not a cube. We will adjoin square roots of
positive integers supported on \(\mathcal P\).
The next argument is an explicit descent on the curve
\(27.\mathrm{a}4\) in the LMFDB~\cite{E104}.
It explains why this choice of primes works.

\begin{lemma}\label{lem:curve104}
Let \(M\) be any compositum of real quadratic fields
whose radicands are positive and supported on \(\mathcal P\).
Then the only affine \(M\)-points of
\[
                      \mathcal E:\quad y^2+y=x^3
\]
are \((0,0)\) and \((0,-1)\).
\end{lemma}

\begin{proof}
Write \(\alpha=\sqrt[3]{2}\) and \(K=\Q(\alpha)\).
For every positive squarefree \(d\) supported on
\(\mathcal P\), including \(d=1\), we first show that
\[
                      E_d:\quad V^2=U^3+16d^3
\]
has rank zero over \(\Q\). These are the quadratic
twists of \(E_1\), which is obtained from \(\mathcal E\)
by \(U=4x,\ V=4(2y+1)\).

For a rational affine point of \(E_d\) the element
\(b=U+2d\alpha\) has norm \(V^2\ne0\). We claim that
all its finite orders are even. There is just one prime
over two and one over three, by the Eisenstein polynomials
of \(\alpha\) and \(\alpha+1\) respectively. Both have
residue degree one. Each prime dividing \(d\) is inert,
since \(X^3-2\) remains irreducible there, and has
residue degree three. In all these cases use the norm.
At any other prime \(p\), a pole of \(U\) has even order
by the curve equation, and \(p\) is unramified.
If \(U\) is integral at \(p\), any prime over \(p\)
dividing \(b\) has \(\alpha=-U/(2d)\) in the residue
field. There is at most one such prime, of residue degree
one, because the discriminant of \(X^3-2\) is \(-108\).
The norm again suffices.

The Minkowski bound for \(K\) is at most
\((4/\pi)(6/27)\sqrt{108}<3\), and the unique ideal
of norm two is \((\alpha)\). Thus \(K\) has class number
one and \(b\) is a square times a unit of positive norm.
The unit rank is one. Modulo squares the positive-norm
units have at most two classes, since \(-1\) has negative
norm. The unit \(\alpha-1\) represents the nontrivial
class. Indeed its norm is one and at the prime above two
every unit square is one modulo \(\alpha^2\), whereas
\(\alpha-1\) is not.

To determine the local class of \(b\), use
\(d\equiv1\bmod8\) and choose \(\sqrt d\in\Q_2\).
Then \(x=U/(4d)\) and \(2y+1=V/(4d\sqrt d)\) give
a point of \(\mathcal E(\Q_2)\), and
\[
              b=d\alpha^4(1+\alpha^2 x).
\]
For \(x\) integral the last factor is one modulo
\(\alpha^2\). Otherwise \(v_2(x)=-2j<0\) by
\(y^2+y=x^3\). Removing the square factor
\(\alpha^2 2^{-2j}\) from \(1+\alpha^2x\) leaves
\[
                2^{2j}x+2^{2j}/\alpha^2\equiv1
                                         \pmod{\alpha^2}.
\]
This rules out the other unit class. Hence \(b\) is
a square in \(K\).

For completeness, let \(r_i\) be the three conjugates
of a square root of \(b\), choosing its sign so that
\(\prod_i r_i=-V\). Put
\(s=\sum r_i,\ w=\sum_{i<j}r_ir_j\), both rational.
Expansion gives
\[
           (U+z)^3+16d^3-(-V-sz)^2=z(z-w)^2 .
\]
The chord and tangent law therefore gives a rational half
of \((U,V)\) at \((U+w,-V-sw)\), including the case
\(w=0\). Every rational point is divisible by two.
Finite generation~\cite[Chapter VIII]{AEC} proves the
rank assertion.

At any finite multiquadratic layer, the rationalised
Mordell--Weil group of \(E_1\) decomposes into character
spaces for the elementary abelian Galois group. The
space for \(d\) comes from \(E_d(\Q)\) by the change
\((U,V)\mapsto(U/d,V/(d\sqrt d))\). Indeed the character
projection is a rational multiple of the signed sum of
conjugate points, and the sum transforms by that character.
All spaces thus vanish. There is no point of order two,
since the required cubic root has degree three. Each layer
embeds into \(\Q_2\). Good reduction of \(\mathcal E\)
at two injects its odd-order torsion into
\(\mathcal E(\mathbb F_2)\), of order three.
The two displayed points and the point at infinity
exhaust every layer.
\end{proof}

\subsection{Geometry and the two local obstructions}

Let \(\mathcal E^\circ\) denote the affine part of
\(\mathcal E\). Over every field in Lemma~\ref{lem:curve104}
the map
\[
      F_{a,t,c}=0 \longrightarrow \mathcal E^\circ,\qquad
       (X,Y,Z,W)\longmapsto(Z,H)
\]
forces \(Z=0\) and \(H=0\) or \(-1\).
The two possible values of \(B_a+cW^2\) are exactly
\(t,t-1\). Locally one may use other points of the curve.

\begin{lemma}\label{lem:geometry104}
All the hypersurfaces of \eqref{eq:chart104}, with
\(a>0\), \(a\equiv1\bmod4\), \(t\in\Z\setminus\{0,1\}\),
are smooth and geometrically integral, have a real point
and have no affine line factor over \(\mathbb C\).
If \(a\) is a product of primes congruent to one modulo
four and every prime dividing \(a\) divides \(t\),
they have smooth integral points at every prime.
The latter conclusion also holds for \(a=5,\ t=5e+2\).
\end{lemma}
\begin{proof}
Over \(\mathbb C\) write \(B_a=UV\) by a linear change.
A singular point would have \(Z=0\), hence \(H=0,-1\).
The derivative \(2H+1\) is then nonzero. Vanishing of the
other derivatives forces \(U=V=0\), and \(W=0\) if
present, contrary to \(t\ne0,1\). Over the coordinate
ring of \(\mathcal E^\circ\), adjoining \(W\) freely
when present, the remaining equation is
\[
                         UV=t+y-cW^2 .
\]
The right side is a nonzero element of a domain. Reduction
of mixed monomials embeds the quotient into the Laurent
polynomial ring in \(U\), proving integrality. The same
split form over \(\mathbb R\) gives a real point.

In three variables every morphism from the affine line to
the surface maps to a constant in \(\mathcal E^\circ\),
since it extends on the base to a map from the projective
line to the complete elliptic curve. Over a general point
the fibre is a multiplicative group, again admitting only
constant maps from the line. A product with an affine
line is impossible.

For four variables write \(V_4\) for the complex threefold
and \(D\) for \(U=0\). Its complement is
\(\mathcal E^\circ\times\mathbb C^\times\times\mathbb C\),
so its second rational cohomology has dimension two.
The divisor \(D\) is the product of a line with the
double cover \(cW^2=t+y\) of \(\mathcal E^\circ\).
The three zeros of \(t+y\) are simple, since
\(x^3=t(t-1)\ne0\) there, and its pole at infinity has
order three. Thus \(D\) is smooth and the completed cover
has genus three by Riemann--Hurwitz. In particular
\(\dim H^1(D,\Q)\ge6\). The sequence of the pair and
the Thom isomorphism give
\[
 H^2(V_4\setminus D,\Q)\longrightarrow H^1(D,\Q)
             \longrightarrow H^3(V_4,\Q).
\]
Consequently \(H^3(V_4,\Q)\ne0\), precluding a product
with a line by the dimension theorem for smooth affine
surfaces~\cite[Theorem~7.2]{Milnor103}.

For the local assertion put \(W=Z=0\). At an odd
\(p\nmid a\), one of \(t,t-1\) is a unit and is
represented modulo \(p\) by the split form or the
finite field norm. The gradient of \(B_a\) there is
nonzero. At \(p\mid a\) in the first family take \(X=0\)
and \(Y^2=t-1\equiv-1\bmod p\). In the second family
at five take \(X=0,\ Y=1\) modulo five.
At two use \(X=0,\ Y=1\) and the odd one of the two
levels. The derivative in \(X\) is odd. Since
\(2H+1=\pm1\) at the chosen levels, Hensel lifting
applies throughout.
\end{proof}

\begin{lemma}\label{lem:exclude104}
Suppose \(\ell,b\) are distinct odd primes at which
\(a\) is a nonsquare unit and
\[
                     v_\ell(t)=v_b(t-1)=1 .
\]
If \(c\ne0\) require in addition
\[
 v_\ell(c)=v_b(c)=1,\qquad
     t/c\bmod\ell,\quad(t-1)/c\bmod b
                 \quad\text{both nonsquares}.
\]
If a field as in Lemma~\ref{lem:curve104} embeds into
both \(\Q_\ell\) and \(\Q_b\), then the hypersurface
has no point over that field.
\end{lemma}
\begin{proof}
At \(\ell\) every nonzero value of \(B_a\) has even
valuation. This follows by scaling to a primitive vector
and using anisotropy modulo \(\ell\). In contrast,
\(t-cW^2\) has odd valuation. For \(W\) of negative
valuation and \(c\ne0\) the second term dominates.
For integral \(W\) the nonsquare condition prevents
cancellation, and \(c=0\) is immediate. This excludes
the level \(t\). At \(b\) the same proof excludes
\(t-1\). By the elliptic curve these are the only
global possibilities.
\end{proof}

\begin{example}\label{ex:quartic104}
Take \(u_i=1009,\ u_j=97,\ p_i=193,\ p_j=73\).
All four primes belong to \(\mathcal P\). Set
\[
 a=u_i u_j=97873,\qquad
 t=u_i u_j^2(p_i-p_j)=1139241720.
\]
At \(\ell=5,\ b=11\) the coefficient \(a\) reduces to
\(3,6\), respectively. For \(c=110\) the two quotients
in Lemma~\ref{lem:exclude104} both reduce to two, a
nonsquare in both fields. Thus over \(\Q\) there is no
point, even though all the local tests pass. The same
holds when \(c=0\). In the field obtained by adjoining
\(r_i=\sqrt{1009\cdot193}\) and \(r_j=\sqrt{97\cdot73}\),
take
\[
            X=2r_j,\qquad Y=97r_i-r_j,\qquad Z=W=0 .
\]
Indeed \(B_a=(Y+X/2)^2-aX^2/4=97^2r_i^2-a r_j^2=t\).
This illustrates two selected primes, without specifying
a full list for the sieve.
\end{example}

\subsection{Choosing the field}

We use Maynard's theorem for linear forms in a Chebotarev
set~\cite[Theorem~3.5]{May73}. Put
\(K_*=\Q(\sqrt[3]{2},\zeta_{24})\), a Galois extension
unramified outside two and three. The cubic splitting field
has group \(S_3\). Its intersection with \(\Q(\zeta_{24})\)
is exactly \(\Q(\sqrt{-3})\), its maximal abelian subfield.
The two nonidentity elements fixing \(\Q(\zeta_{24})\)
in \(\operatorname{Gal}(K_*/\Q)\) form one conjugacy class.
It gives exactly \(\mathcal P\), since at a split cyclotomic
prime the cubic has a root precisely for trivial action on
its roots. In particular, we can choose a prime in
\(\mathcal P\) with any specified unit residues at finitely
many primes greater than three. We can also require it to
be one modulo any fixed positive integer coprime to those
primes. Indeed in a larger cyclotomic compositum the only
compatibility with the cubic splitting field is still at
\(\Q(\sqrt{-3})\). Apply Chebotarev~\cite{Cheb51}.

\begin{lemma}\label{lem:cluster104}
There is an absolute \(k\ge2\) with the following property.
Take distinct positive \(h_i\), \(1\le i\le k\), all
multiples of \(24\prod_{p\le k}p\). Let \(S\) be any
finite set of sufficiently large primes, the lower bound
depending only on \(k\). There are arbitrarily large \(n\)
such that all \(n+h_i\) are nonzero squares modulo every
member of \(S\) and at least two \(n+h_i\) lie in
\(\mathcal P\).
\end{lemma}
\begin{proof}
Take the length given by Maynard's theorem for \(K_*\),
the indicated conjugacy class and two primes.
For \(l\in S\) keep just the \(r\le k\) distinct shifts
modulo \(l\). Expanding the product of the \(r\) factors
\((1+\chi(n+h_i))/2\) for the quadratic character, and
subtracting at most \(r\) for the zeros, gives at least
\[
                    2^{-k}l-k\sqrt l-k
\]
choices. Here every nonempty subproduct has distinct
linear factors, so the Weil bound applies
\cite[Theorem~5.41]{LN}. Take for example
\(l>4^{k+2}(k+1)^2\).

Put \(D=\prod_{l\in S}l\), and choose a common positive
residue \(b_0\) meeting these restrictions and congruent
to one modulo 24. Use the forms \(Dv+b_0+h_i\).
Their slope is prime to the discriminant of \(K_*\).
At primes of \(D\) the forms are always units.
At all other primes at most \(k\) classes are forbidden,
and only one when the prime is at most \(k\).
Thus the list is admissible. Maynard's theorem supplies
arbitrarily large \(v\) with two successful forms.
Take \(n=Dv+b_0\). The starting threshold may depend
on all the forms. Only the length \(k\) must be independent
of the previous choices.
\end{proof}

\begin{lemma}\label{lem:threeprimes104}
Let \(t\) be positive with \(t\equiv20\bmod24\) and \(5\nmid t\).
Put
\(c=5t(t-1)\), and take a finite set \(S\) of primes
\(l>5\) not dividing \(t\). There are arbitrarily large
pairwise distinct primes \(p,q,r\in\mathcal P\), each a
square modulo every \(l\in S\), such that
\begin{equation}\label{eq:triple104}
                        p-5q+36cr=t .
\end{equation}
Here the minimum of the three primes can be arbitrarily large.
\end{lemma}
\begin{proof}
We apply Frei and Tinkov\'a~\cite[Corollary~1.6]{FT50}
to three forms with pairwise independent linear parts.
First arrange the square classes. For each \(l\in S\)
choose a nonzero square \(r_0\) modulo \(l\) for which
\(t-36cr_0\ne0\). There is at most one forbidden value.
The equation
\[
                 A^2-5B^2=t-36cr_0
\]
has \(l-(5/l)\) solutions over \(\mathbb F_l\) by the
split form or the finite field norm. At most four have
a zero coordinate. Take \(q_0=B^2\), so
\(t+5q_0-36cr_0=A^2\) is a nonzero square there.

Let \(M=24\prod_{l\in S}l\). Combine these choices by
the Chinese remainder theorem, taking \(q_0,r_0\) both
one modulo 24. The forms in variables \(u,v\) are
\[
       q=q_0+Mu,\qquad r=r_0+Mv,\qquad p=t+5q-36cr .
\]
All are one modulo 24 and units at the primes of \(M\).
At any other prime \(l\) one can avoid the at most three
lines of zeros in \(\mathbb F_l^2\), since \(l\ge5\)
and the coefficient of \(u\) in the third form is nonzero
unless \(l=5\). At five the third form is the constant
\(t\bmod5\). This is nonzero by hypothesis.

In each slot use \(K_*\) and the conjugacy class above.
Its maximal abelian subfield is \(\Q(\zeta_{24})\), since
the commutator subgroup is the order-three subgroup
acting on the cubic roots. The conductor condition of
the corollary holds since all three forms are one
modulo 24. If a multiple of 24 is used, choose unit
values at its extra prime factors as just proved and
apply the Chinese remainder theorem. Finally take
the open cone
\[
                  v>0,\qquad 8cv<u<10cv.
\]
All linear parts are positive and bounded below
by a positive multiple of \(v\). The corollary now gives
infinitely many integral pairs in this cone.
Bounded \(v\) would leave only finitely many. Thus
all three primes can exceed any prescribed bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:elliptic104}]
Fix a many-one complete computably enumerable set
\(\mathcal A\subseteq\mathbb N\) with finite computable
enumeration stages. Use \(k\) of Lemma~\ref{lem:cluster104}
and \(m=\binom{k}{2}\). Choose the distinct interpolation
nodes \(z_r=2r\), \(1\le r\le m\), and set
\[
                      J=\prod_{r<s}|z_s-z_r| .
\]
All primes used for the local obstructions will be
distinct, greater than \(J+5\) and above the bound in
Lemma~\ref{lem:cluster104}. We call them labels.
The two families below share one field. At stage \(n\)
assign the data for input \(n\) in both families, then
act on each input at most \(n\) already enumerated and
not previously treated. All primes introduced as new
labels, coefficients or factors of radicands are taken
larger than those previously used. A reserved coefficient
can occur in its intended radicand at a later stage.

\paragraph{Data for a finite list of quartics.}
For each \(i>j\) in the list of length \(k\) choose
two labels \(\ell_{ij},b_{ij}\) splitting in all earlier
layers, by taking them one modulo eight and every earlier
prime factor of the radicands. This works by reciprocity.
Next choose distinct primes \(u_i\in\mathcal P\),
one modulo \(4J\), square modulo every label of earlier
inputs, and satisfying
\[
          (u_i u_j/\ell_{ij})=(u_i u_j/b_{ij})=-1 .
\]
The two primes for a pair are used only by that pair.
At either one require one coefficient to be a nonsquare
and every other coefficient a square. These choices are
possible by the cyclotomic compatibility just proved.

Choose \(0<h_1<\cdots<h_k\) multiples of
\(24J\prod_{p\le k}p\). For \(i>j\) put
\[
       a_{ij}=u_i u_j,\qquad
       t_{ij}=u_i u_j^2(h_i-h_j).
\]
Require \(t_{ij}\equiv\ell_{ij}\bmod\ell_{ij}^2\) and
\(t_{ij}\equiv1+b_{ij}\bmod b_{ij}^2\).
The Chinese remainder theorem applies to these conditions
on differences, since at each new prime there is only
one pair and its coefficient is invertible. Increase the
representatives in order. For four variables choose
\(c_{ij}>0\) a multiple of \(J\) satisfying
Lemma~\ref{lem:exclude104} at this pair of labels.
Prescribe \(c_{ij}/\ell_{ij}\) and \(c_{ij}/b_{ij}\)
modulo the corresponding primes and again use the
Chinese remainder theorem. For three variables take zero.

\paragraph{Data for the one-parameter families.}
Choose a fresh prime \(b\equiv2\bmod5\) and then a fresh
prime \(\ell\) such that
\[
 \ell\equiv5\bmod12,\quad\ell\equiv3\bmod5,\qquad
                  4\ell\equiv1+b\bmod b^2 .
\]
Require both primes to be one modulo all prime factors of
the previous radicands. These factors are greater than five
and one modulo four. Thus the progressions are compatible,
and reciprocity gives splitting in the previous layers.
Take \(t=4\ell,\ e=(t-2)/5\). Now
\(t\equiv20\bmod24\), \(t\equiv2\bmod5\), and five
is a nonsquare at each label. For \(c=5t(t-1)\) the two
unit ratios reduce to
\[
          t/c\equiv-1/5\bmod\ell,\qquad
                 (t-1)/c\equiv1/5\bmod b.
\]
Both are nonsquares since \(\ell\equiv1\bmod4\).
Thus Lemma~\ref{lem:exclude104} works for this \(c\)
and also for \(c=0\).
All data assigned up to a specified stage can be
computed by finite simulation of the enumeration,
once the acceptance step below is described.

\paragraph{Adjoining the square roots.}
When an input is accepted, apply Lemma~\ref{lem:cluster104}
to its \(h_i\), with \(S\) all current labels from other
inputs. Find two successful primes
\(p_i=n'+h_i,\ p_j=n'+h_j\), with \(i>j\), above
all primes used so far and above \(2^n\). Adjoin
\[
                 r_i=\sqrt{u_i p_i},\qquad
                 r_j=\sqrt{u_j p_j}.
\]
These radicands are squares at every label in \(S\).
For either arity the pair \((i,j)\) now has the integral
point
\[
    X=2r_j,\quad Y=u_jr_i-r_j,\qquad Z=0,\quad W=0
                      \quad\text{when present}.
\]
Indeed \(B_{a_{ij}}(X,Y)=u_i u_j^2(p_i-p_j)=t_{ij}\).
The two square roots cost at most degree four.

For the same accepted input use Lemma~\ref{lem:threeprimes104}
with \(t=4\ell,\ c=5t(t-1)\). No member of \(S\)
divides \(t\), since the labels are distinct odd primes.
Take \(p,q,r\) above all previously used primes and
\(2^n\). Adjoin their square roots. The substitution
\[
   X=2\sqrt q,\qquad Y=\sqrt p-\sqrt q,\qquad
                    W=6\sqrt r,\qquad Z=0
\]
gives \(B_5+cW^2=p-5q+36cr=t\). This proves the
integral assertion for the single quaternary quartic,
with degree at most eight for the field of definition.

For the ternary field assertion find another fresh prime
\(q\in\mathcal P\) above \(2^n\), square modulo every
label in \(S\) and nonsquare modulo both five and the
label \(\ell\) just used. We reuse \(q\) for this new prime. Adjoin \(\sqrt q\).
The equation \(B_5(X,Y)=\ell\) has a point in
\(K=\Q(\sqrt q)\). To see this write
\(B_5=(Y+X/2)^2-5(X/2)^2\). At the place over
\(\ell\), five is a square by the unramified quadratic
extension. At the place over five, \(\ell\) is a square
for the same reason. At other odd primes use the
finite field norm and lift. At two use \(X=0,\ Y=1\)
modulo two and the unit derivative in \(X\), and at
infinity use the split form. Hasse--Minkowski applied
to the homogenisation supplies a nonzero zero over
\(K\). Five is not a square in \(K\), so the last
coordinate is nonzero. Doubling both coordinates of the
resulting representation of \(\ell\) gives a representation
of \(4\ell=t\), hence a field point at \(Z=0\).

The prime searches just used terminate by the
prime theorems above. The proof fixes an integer
\(k\) supplied by a theorem for one fixed field and
two primes. It needs neither a numerical value of its
optimal length nor a computable bound on the threshold
in the asymptotic estimate.

\paragraph{The union.}
Every nonempty stage has a separate prime above \(2^n\)
in each new radicand, occurring just once, absent at
earlier stages and in the other radicands at that stage.
The parity matrix is the identity. Lemma~\ref{lem:inertia103c}
gives effective Northcott and decidable membership.
Infinitely many acceptances give infinite degree.
By construction Lemma~\ref{lem:curve104} applies throughout.
At every negative input all its labels split in every
finite layer. Each layer embeds into each corresponding
local field, so Lemma~\ref{lem:exclude104} excludes every
proposed solution. Lemma~\ref{lem:geometry104} supplies
all the geometric and local assertions.

The maps from the enumeration index to the lists or to
the integer \(e\) are computable. A decision algorithm
on individual quartics would decide the finite disjunction
and hence \(\mathcal A\). The parameter sets in
part (iii) at the asserted endpoints are computably
enumerable by decidability of membership.
This proves the theorem.
\end{proof}

\begin{remark}\label{rem:alone104}
For part (iii) alone one can omit all data for the lists,
the constant \(k\), and the two square roots supplied by
Maynard's theorem. Start with labels greater than eleven.
The remaining stage rules and the inertia argument apply
unchanged. In particular the four-variable assertion
admits this construction without a prime cluster bound.
\end{remark}

\begin{example}\label{ex:triple104}
Take \(\ell=1913,\ b=7,\ e=1530,\ t=7652\) and
\(c=292727260\). The ratios at the two labels are
\(765\) and \(3\), both nonsquares. The primes
\[
                   (p,q,r)=(192321821977,192321810721,73)
\]
belong to \(\mathcal P\) and satisfy \eqref{eq:triple104}.
The preceding substitution therefore gives an integral
point over \(\Q(\sqrt p,\sqrt q,\sqrt r)\).
All three primes are squares modulo both \(646433\) and
\(67\), the labels for another parameter \(e'=517146\).
Thus the latter equation has no point even over this
degree-eight field. The script
\path{verification104/triples104.py} checks the arithmetic
in the basis of eight square-root monomials, as well as
the residues. These small labels illustrate the local
conditions independently of the increasing size thresholds
of the construction.
\end{example}

\section[Combining the quartic tests]{A single equation over all the intermediate rings}
\label{sec:combine104}

The list in Theorem~\ref{th:elliptic104}(ii) occurs
because Maynard's theorem chooses a pair without naming
it in advance. In four variables this also reduces the
degree of the witness field from eight to four. Introducing an extra discrete variable
for that pair would change the arity. Instead we use
the fact that the first coordinate of every affine
point of \(\mathcal E(L)\) is zero.

\begin{theorem}\label{th:combine104}
For each arity three and four there is a computable map
from the index of a program to a single integer polynomial
in that many unknowns, of degree bounded by an absolute
constant. The equation defines a smooth geometrically
integral affine hypersurface with a real point and smooth
integral points at every prime. If the program halts on
input zero, it has an integral point in a subfield of
\(L\) of degree at most four. Otherwise it has no
\(L\)-point. In particular this is one many-one reduction
for all rings \(\mathcal O_L\subseteq R\subseteq L\).
\end{theorem}
\begin{proof}
Use the complete set of programs halting on zero.
Number the pairs by \(r=1,\ldots,m\), and write
\(a_r,t_r,c_r\) for their data. Retain the nodes
\(z_r=2r\) and set \(g(Z)=\prod_r(Z-z_r)\).
Interpolate \(a_r,t_r,c_r\) at these nodes by
\(A,T,C\) of degree less than \(m\). The values of
\(a_r-1,t_r,c_r\) are multiples of \(4J,J,J\),
respectively. Since every Lagrange denominator divides
\(J\), we have
\[
           (A-1)/4,\ T,\ C\in\Z[Z].
\]
For a suitable integer \(\lambda\) use the equation
\begin{equation}\label{eq:combine104}
 D(D+1)=g(Z)^3,\qquad
 D=B_{A(Z)}(X,Y)+C(Z)W^2-T(Z)-\lambda g(Z).
\end{equation}
In arity three take \(C=0\) and omit \(W\). Its degree
is at most \(\max(2m+2,3m)\). Every solution over \(L\)
gives the point \((g(Z),D)\) on \(\mathcal E\), hence
\(Z=z_r\) and \(D=0,-1\). It therefore gives a point
of the old quartic for that pair, with its old third
coordinate equal to zero. Conversely the required integral
lifts use \(Z=z_r\). The local proofs at \(Z=0\) for
the old quartics use only derivatives in \(X,Y\), so
they also apply at the new nodes. Real points lift in the
same way.

It remains to choose \(\lambda\) for smoothness.
The polynomial \(1+4g^3\) is squarefree. Between two
successive roots of \(g\) there is exactly one critical
point of \(g\), and these account for all critical points.
At the midpoint the absolute value of \(g\) is at least
one, so the same is true at that critical point. Thus it
cannot be a zero of \(1+4g^3\). For \(m=1\) there
are no critical points.

Put
\[
  R_\lambda=(T+\lambda g)(T+\lambda g-1)-g^3 .
\]
As a quadratic in \(\lambda\) its discriminant is
\(g^2(1+4g^3)\). It has no factor depending only on
\(Z\), since it is nonzero at every node. Hence it is
squarefree in \(\mathbb C[Z,\lambda]\), and it is
squarefree in \(Z\) at all but finitely many integer
specialisations. None of the zeros of \(A\), or of \(C\)
when present, is a node. Avoiding finitely many additional
specialisations makes \(R_\lambda\) coprime to each of
these polynomials. These requirements can all be tested
by polynomial gcd computations.

If \(2D+1=0\), the derivative in \(Z\) of the defining
equation is nonzero by squarefreeness of \(1+4g^3\).
Otherwise at a singular point the derivatives of the
quadratic form in its variables vanish, so the form
itself vanishes by homogeneity. Thus \(R_\lambda=0\).
Our coprimalities make the form nondegenerate there, so
all its variables are zero. Now \(R_\lambda'=0\)
would be necessary, again impossible.

Finally the affine curve \(d(d+1)=g(Z)^3\) is integral
over \(\mathbb C\) by the nonsquare discriminant.
Over its function field the remaining equation is a
nondegenerate quadratic form in at least two variables
at the nonzero level \(d+T+\lambda g\). This level is
nonzero since \(d\notin\mathbb C(Z)\).
The affine quadric is geometrically integral by the rank
of its homogenisation. Monicity in \(Y\) makes the full
ring inject into this generic fibre ring. This proves
geometric integrality.
\end{proof}

The reduction at the two endpoints is many-one complete,
since their membership algorithms allow enumeration of
points. At a general intermediate ring no computability
of its presentation is assumed. The common reduction
still proves undecidability. The proof uses two quadratic
integers from subfields that vary with the input and its
time of acceptance. In particular it does not give an
algorithm for producing an ordinary integral point from
an affirmative field point.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}